\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage{xurl}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={A Computation Gives 350, 379, and 576 for the Schur--van der Waerden Numbers at Lengths 13, 14, and 15},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\SW}{\operatorname{SW}}
\newcommand{\Z}{\mathbb Z}

\title[Schur--van der Waerden interval thresholds]{A Computation Gives 350, 379, and 576 for the Schur--van der Waerden Numbers at Lengths 13, 14, and 15}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25693339}{December 27, 2026, 17:45 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/RHHTF.MVNTG}{mathpreprints.org/RHHTF.MVNTG}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Let $\mathrm{SW}(t)$ be the least positive integer $N$ such that every
red--blue coloring of $\{1,\ldots,N\}$ contains a red solution of $x+y=z$,
allowing $x=y$, or a blue $t$-term arithmetic progression of positive common
difference, with no symmetry or periodicity restriction. Subject to the
computer-assisted checks reported in Section~3, $\mathrm{SW}(13)=350$,
$\mathrm{SW}(14)=379$, and $\mathrm{SW}(15)=576$. At each threshold we
partitioned the unrestricted Boolean formula into cases and checked full
partition coverage with two different checker implementations. At lengths $13$ and $14$, every terminal refutation was verified by both
implementations. At length $15$, every terminal refutation passed two builds
of one LRAT checker implementation, while a second independent implementation
replayed only the $86$ retained terminal proof files out of $158{,}478$. Under
the same computational premises, the largest
admissible cyclic modulus is $29$ at lengths $13$ and $14$ and $41$ at length
$15$, with no modulus cutoff and allowing composite moduli and all nonzero
cyclic steps. Separately, small finite checks independent of the large
refutations show that the intervals of lengths $349$ and $378$ admit exactly
two and nine colorings of shortest period $29$, respectively, and that on
length $575$ at $t=15$ there is a unique admissible coloring of shortest
period $41$, from which any other admissible coloring must differ in at
least thirty positions (without asserting that another coloring exists). We
specify all three base formulas in full. The proof files are not distributed,
so independent verification of the upper bounds requires fresh
refutations.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/RHHTF.MVNTG}{mathpreprints.org/RHHTF.MVNTG} and \href{https://github.com/david44hello/paper_schur-van-der-waerden-13-14/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-27, 17:45 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25693339}{doi:10.5281/zenodo.25693339} (latest \href{https://doi.org/10.5281/zenodo.25693338}{25693338}) \textperiodcentered{} \href{https://github.com/david44hello/paper_schur-van-der-waerden-13-14/tree/v1}{GitHub v1}
\item \textbf{2026-12-29, 08:45 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25746341}{doi:10.5281/zenodo.25746341} \textperiodcentered{} \href{https://github.com/david44hello/paper_schur-van-der-waerden-13-14/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_schur-van-der-waerden-13-14/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}
For integers $N\ge 1$ and $t\ge 2$, write $[N]=\{1,\ldots,N\}$. A red--blue
coloring of $[N]$ is \emph{admissible} (at length $t$) if it contains neither
a red solution of $x+y=z$, allowing $x=y$, nor a blue $t$-term arithmetic
progression of positive common difference. There is no symmetry or
periodicity restriction. Any initial segment of an admissible coloring
remains admissible. The \emph{Schur--van der Waerden number} $\SW(t)$
is the least $N\ge 1$ for which $[N]$ admits no admissible coloring at length $t$.

Buehler \cite[Theorems 2, 3 and 5]{B} gives checked values through
$t=12$ and a periodic construction yielding $\SW(t)\ge 29(t-1)+2$
for $t\ge 12$. \'Swiergocki \cite{J} gave an independent $88$-red-point
coloring of $[349]$ and reported three related solvers returning
unsatisfiable at $350$ without a proof certificate. His later
comment \cite{J14} supplies a coloring on $378$ points and describes
inconclusive solver runs at larger lengths, and his modulus-$41$
construction \cite{J15} provides the cyclic example for $t=15$.
Buehler \cite[\S 6, questions 1 and 2]{B} asks for a checked
refutation at $350$ and for the value of $\SW(14)$; in \cite[\S 4.2]{B} he
also gives the interval lower bound $\SW(15)\ge 576$ from \'Swiergocki's
modulus-$41$ set together with his endpoint argument, and reports conditional
comparisons of cyclic moduli through $125$, $99$, and $77$ at lengths $13$,
$14$, and $15$, respectively.

The upper bounds below are computer-assisted: Section~\ref{sec:check}
specifies all three unrestricted SAT encodings in full and reports the
partition and checker verifications. In particular, every terminal refutation
at lengths $13$ and $14$ was checked by two distinct checker implementations,
whereas at length $15$ every terminal refutation passed two builds of one
LRAT checker implementation, full partition coverage passed both
implementations, and a second independent implementation replayed only the
$86$ retained terminal proofs out of $158{,}478$.

\begin{theorem}\label{thm:main}
Given the checked finite exclusions in Section~\ref{sec:check}---that is,
assuming the reported terminal refutations are valid for their stated inputs
and the terminal cases cover every assignment---we have
\[
  \SW(13)=350,\qquad \SW(14)=379,\qquad \SW(15)=576 .
\]
\end{theorem}

As an immediate consequence, Section~\ref{sec:moduli} removes the modulus
cutoffs in the cyclic formulation of Meng \cite[\S 1]{M} and Buehler
\cite[\S 4.2]{B}, establishing that the largest admissible cyclic modulus
$M(t)$ (defined in Section~\ref{sec:moduli}) satisfies $M(13)=M(14)=29$ and
$M(15)=41$ under the same computational premises. Independently of the large refutations, small
reproducible finite checks classify the shortest-period admissible colorings
on $[320]$, $[349]$, and $[378]$ (Section~\ref{sec:period29}) and establish
both period-$41$ uniqueness and a Hamming separation bound at length $15$
(Section~\ref{sec:rigidity}): on $[575]$ there is exactly one admissible
coloring of period $41$, and any other admissible coloring on $[575]$ differs
from it in at least $30$ positions. That separation result uses only small
finite checks and does not assert the existence of a second coloring.

\section{Lower examples}
For $t=13$ and $t=14$, use the red residue set $B=\{1,3,7,12,17,22,26,28\}$
modulo $29$ from \cite[Theorem 3]{B}. As noted in \cite[Remark 4]{B},
\'Swiergocki also used this residue set at $t=14$ \cite{J14}.
Adding pairs, with repetition, gives
$B+B=(\Z/29\Z)\setminus B$. For each nonzero step $d$ modulo $29$,
let $L(d)$ be the longest run outside $B$ when stepping by $d$.
To compute $L(d)$, list the least nonnegative residues in $d^{-1}B$
in increasing order, append the first plus $29$, and subtract one from
the largest successive gap. Reversing direction gives $L(29-d)=L(d)$.
For the set $B$ itself the values are
\[
\begin{array}{c|rrrrrrrrrrrrrr}
 d &1&2&3&4&5&6&7&8&9&10&11&12&13&14\\
 \hline
 L(d)&4&11&5&10&11&7&5&7&7&10&10&4&10&7
\end{array}
\]
For $t=13,14$ color $[29(t-1)+1]$ red exactly on $B$ modulo $29$.
The sum calculation excludes red sums. Progressions of nonzero step
modulo $29$ cannot stay blue by the table. A positive step divisible
by $29$ forces step $29$ and initial term $1$, which is red.
There are $8(t-1)+1$ red positions, giving $97$ on $[349]$ and
$105$ on $[378]$.

For $t=15$, work in $\Z/41\Z$ and put
\[
 R=\{1,4,10,16,18,23,25,31,37,40\}.
\]
This is $14$ times the set $\{3,7,11,12,13,28,29,30,34,38\}$ given by
\'Swiergocki \cite{J15}. Adding each pair in $R$, including doubles, gives
$R+R=(\Z/41\Z)\setminus R$. To check all nonzero steps $d$ modulo $41$, sort
$uR$ for $u=d^{-1}$ in increasing residue order and take the largest gap
between successive members, including the wrap. The gaps for $d$ and $-d$
coincide. For $u=1,\ldots,20$ in order the maximum gaps are
\[
6,11,15,6,11,12,15,11,11,6,\quad
15,15,15,12,12,6,12,6,12,11.
\]
A gap of at most $15$ leaves at most $14$ consecutive nonmembers for every
nonzero step $d$ modulo $41$, so modulus $41$ is admissible at length $15$
(in the cyclic sense of Section~\ref{sec:moduli}).

Color the positions in $[575]$ red precisely on $R$ modulo $41$ (giving
$10\cdot 14+1=141$ red positions). Modular sum-freeness rules out a red sum.
Steps up to $40$ are covered by the gap calculation. As in Buehler's endpoint
argument \cite[Theorem 3 and \S 4.2]{B}, the only $15$-term progression of
step $41$ on $[575]$ starts at $1$, and all its terms are red. Larger steps
do not fit.

\section{The finite exclusions}\label{sec:check}

\subsection{Formula}\label{subsec:formula}
Use one Boolean variable $X_i$ for each $i\in[N]$, true when $i$ is red.
Write $F_{N,t}$ for the conjunction of the following clauses, with
duplicate literals inside a clause written only once.
\begin{align*}
 &\neg X_x\lor\neg X_y\lor\neg X_{x+y}
    &&(1\le x\le y,\ x+y\le N),\\
 &\bigvee_{j=0}^{t-1} X_{a+jd}
    &&(a,d\ge 1,\ a+(t-1)d\le N).
\end{align*}
In particular the clause for $x=y$ is $\neg X_x\lor\neg X_{2x}$.
The first family excludes precisely red sums. Each clause of the second
family is true exactly when at least one term of the indicated progression
is red. Thus satisfying assignments correspond bijectively to admissible
colorings. We impose no periodicity or symmetry condition.

For fixed $x$ there are $N-2x+1$ choices of $y$ when $x\le N/2$.
For fixed $d$ there are $N-(t-1)d$ possible starts when
$d\le D=\lfloor(N-1)/(t-1)\rfloor$. Summation gives
\[
 \lfloor N^2/4\rfloor + DN - (t-1)D(D+1)/2
\]
clauses. Both families occur in \cite[\S 2]{B}.
The sum column below includes the doubling clauses.
\[
\begin{array}{rrr|rrrr}
 N&t&D&\text{doublings}&\text{sums}&\text{progressions}&\text{total}\\\hline
 350&13&29&175&30{,}625&4{,}930&35{,}555\\
 379&14&29&189&35{,}910&5{,}336&41{,}246\\
 576&15&41&288&82{,}944&11{,}562&94{,}506
\end{array}
\]
For an exact DIMACS input, use ASCII, decimal integers without leading
zeros, one space between fields, no trailing spaces, LF after every line
(including the last), one line for the header and one line per clause, no
blank lines, and no comments. The header is
\texttt{p cnf} followed by $N$ and the clause count (for instance
\texttt{p cnf 576 94506} at length $15$, which has $2{,}048{,}309$ bytes).
First list the sum clauses in increasing lexicographic order of $(x,y)$,
writing $-x,-y,-(x+y)$ in that order and omitting the second entry
when $x=y$. Then list the progression clauses in increasing lexicographic
order of $(d,a)$, with the positions in increasing order.
End each clause with a separate zero. The SHA-256 digests of these
three inputs in table order are
\begin{center}
\scriptsize\ttfamily
89d65d4bf6f34829014bf272ab75bc7e446ff48c8926fc266ff207c2e06ecac3\\
cba4923ad7dbdd5cab767bc80a1a84c321044dbc5f737dff333ab2ffae92246a\\
36a510afcb12bf7cff447bd89c77e65566d7174ec78ea9a0fa80e3e1ae7f50ff
\end{center}

\subsection{Evidence for the finite exclusions}
The three computational premises are that $F_{350,13}$, $F_{379,14}$, and
$F_{576,15}$ are unsatisfiable. Here we report the checks underlying these
premises. The following account does not itself constitute a replayable
certificate, and the verification scope at length $15$ differs from that at
lengths $13$ and $14$ as detailed below.

For each base formula, the external computation partitioned the assignment
space into an initial exhaustive family of sign patterns on a fixed set of
distinct variables, appending one unit clause per decision, and recursively
refuted or subdivided cases until reaching terminal cases. Every child
retains every decision of its parent and adds decisions on fresh distinct
variables. The following are the recorded counts of terminal cases and total
uncompressed bytes of the initial refutations.
\[
\begin{array}{r|rr}
 N&\text{terminal cases}&\text{bytes}\\\hline
 350&1{,}128&7{,}421{,}526{,}960\\
 379&3{,}847&78{,}345{,}007{,}926\\
 576&158{,}478&3{,}421{,}195{,}524{,}041
\end{array}
\]

\paragraph{Partition.}
In each run, the audit compared the initial lists in order with the full set
of sign patterns on the prescribed variables, each occurring once. It checked
that every list used distinct variable indices in $[N]$ and that each child
began with its parent's entire list. This excludes contradictory decisions
within a case. Thus a list of $k$ decisions fixes a proportion $2^{-k}$
of all assignments.
The audit checked pairwise opposition of siblings on at least one
variable, and that their weights sum exactly to the weight of the
parent. Hence their union is exactly the parent.
The audit traversed all initial cases, including those never subdivided.
Every declared child was matched to its recorded path and decisions,
each record was reached once without omissions or duplicates, and all
terminal weights summed to one.
An enumeration by sum total and by progression endpoints checked the
clause sets. For every recorded case in the partition, the audit regenerated
the input, including all decisions, and matched it to the recorded SHA-256
digest.

\paragraph{An additional coverage certificate.}
Number the terminal cases in order of their records, omitting subdivision
records. For the $j$th list $(\ell_1,\ldots,\ell_k)$ of signed literals
form the clause $D_j=\neg\ell_1\lor\cdots\lor\neg\ell_k$.
An assignment missed by all the lists would satisfy every
such clause. We checked that their conjunction is unsatisfiable in
each of the three runs. Because a recorded subdivision event can group
multiple binary choices, we did not infer binary structure merely from
weights; instead, we reconstructed the full binary prefix tree directly from
the ordered terminal decision lists alone.
No list was repeated or was a proper prefix of another, and
every internal prefix continued with exactly the two opposite signs of a
single fresh variable.
In this full binary tree, a subdivision into $r$ cases
contributes $r-1$ binary decisions. Sibling clauses are $C\lor X_i$ and
$C\lor\neg X_i$, where $C$ negates the common prefix. Resolving each
sibling pair from the leaves to the root gives the clause for its parent and
eventually the empty clause. The resulting textual LRAT certificates, of
$1{,}127$, $3{,}846$, and $158{,}477$ resolution steps for $N=350$, $379$,
and $576$, respectively, passed both checker implementations~\cite{P,T}.
These checks concern coverage alone and exclude no individual coloring from
the original problems.

\paragraph{Matching cases to files.}
For a base with $M$ clauses, case $j$ has header
\texttt{p cnf} followed by $N$ and $M+k$. Its body is the unchanged
base body followed by one line per decision in list order, each with
the signed literal and a separate zero. The final check took the lists
in record order and compared the $j$th coverage clause literal by
literal with their sign reversal for case $j$. It checked the number
of clauses as well. For that same case it reconstructed the input
digest from the new header, the base body and those $k$ unit lines.
The case identifier was the path in the subdivision tree. Matching
by this identifier tied each reconstructed input to exactly one
verification record, even if two proof files had the same digest.

\paragraph{Terminal refutations.}
For every terminal formula across all three runs, an external SAT solver
generated a binary LRAT refutation~\cite{P}. Two separately compiled builds
of an LRAT checker checked each proof against its input by reverse unit
propagation: to verify a step, the checker assumes the negation of the
proposed clause and obtains a contradiction by unit propagation with the
indicated clauses, and derivation of the empty clause refutes the input.
Both builds had to accept the proof, with the input and proof hashes
unchanged across the checks. These two builds share an implementation and
may share defects.

At $350$ and $379$, the initial pass retained the largest proof from each
run, and three additional proofs selected by digest at $379$. All five passed
replay against reconstructed inputs and their recorded sizes and hashes; the
other original streams were discarded. At $576$, the $158{,}478$ terminal
proofs totaled $3{,}421{,}195{,}524{,}041$ bytes; $86$ proof files
($1{,}787{,}402{,}589$ uncompressed bytes) were retained and the other
$158{,}392$ were discarded after checking.

\paragraph{Additional verification with a second implementation.}
At lengths $13$ and $14$, we reconstructed every terminal input and
regenerated its refutation. Each input matched its original SHA-256 digest,
and each regenerated proof matched its original byte count and digest.
Both the LRAT checker and a separately implemented propagation-redundancy
checker~\cite{T} accepted all $1{,}128+3{,}847$ regenerated proofs. This
repeats all terminal refutations at $350$ and $379$ with a second
implementation.

At length $15$, we did not regenerate or replay the $158{,}392$ discarded
terminal proofs with a second implementation. Instead, we decompressed all
$86$ retained terminal files ($1{,}787{,}402{,}589$ uncompressed bytes) to
their original binary LRAT format and passed them directly, without
conversion, to both builds of the first checker and to the second
independent checker implementation~\cite{T}; all accepted every retained
file. Thus at $t=15$, the two-implementation check covers the full partition
coverage proof and the $86$ retained terminal proofs, while all $158{,}478$
terminal proofs passed two builds of the first checker.

Whenever both implementations checked a terminal proof, each received the
reconstructed input and the same binary proof without conversion. We checked
the input and proof digests again after these checks. The separate coverage
proofs used textual LRAT. We cite~\cite{T} for the original checker design
only, and we make no claim here about formal verification of the binary
parser or of our overall computation.

We retained all $1{,}128$ regenerated proofs at $350$ and $281$ at
$379$ internally. For the other $3{,}566$ cases at $379$ we kept
the verification records and discarded the regenerated proof files.
Of the four original samples at $379$, only the largest belongs to
the $281$ cases with retained regenerated proofs. Thus the files
kept across both passes at $379$ cover $284$ distinct terminal cases.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The lower examples in Section~2 show that $\SW(13)\ge 350$,
$\SW(14)\ge 379$, and $\SW(15)\ge 576$. By the reported coverage checks
every assignment is included in some terminal case, and by the reported
terminal checks no such case admits a satisfying assignment. The encoding in
Section~\ref{sec:check} thus rules out every admissible coloring at
$350$, $379$, and $576$, giving the matching upper bounds. Every longer
coloring restricts to an initial segment of those lengths.
\end{proof}

\paragraph{Scope.}
The results of Theorem~\ref{thm:main} depend on the stated external
computations. Readers can check the lower examples, reconstruct all three
unrestricted base formulas, and reproduce the small enumerations and
rigidity checks below from the paper.
We distribute no decision lists, partition records, coverage certificates,
terminal proofs, logs, scripts or run settings. The counts and digests cannot
themselves certify unsatisfiability or enable an audit of the reported
executions. Independent verification of the upper bounds requires fresh refutations;
for example, one can reconstruct each base input as in
Section~\ref{subsec:formula} and check a refutation of that input directly.

\section{Largest admissible moduli}\label{sec:moduli}
As in \cite[\S 1]{M}, call an integer $q\ge 2$ \emph{admissible} at length
$t$ if some $A\subseteq\Z/q\Z$ satisfies $(A+A)\cap A=\varnothing$ and meets
every sequence $(a+jd)_{j=0}^{t-1}$ with $d\ne 0$ modulo $q$.
The sum condition includes repetitions ($x=y$), all moduli $q\ge 2$
(including composite moduli) are allowed, and a sequence may revisit residues
when $d$ has small order. Write $M(t)$ for the largest such $q$ when it
exists. Buehler \cite[\S 4.2]{B} reports conditional checks of optimality of
$29$ through modulus $125$ for $t=13$ and $99$ for $t=14$, and of $41$ through
modulus $77$ for $t=15$. The interval exclusions remove the modulus cutoff
in all three cases.

\begin{corollary}\label{cor:moduli}
Under the computational hypotheses of Theorem~\ref{thm:main},
\[
  M(13)=29,\qquad M(14)=29,\qquad M(15)=41 .
\]
\end{corollary}
\begin{proof}
The cyclic gap calculations in Section~2 show that $B$ works for $q=29$ at
$t=13,14$ and that $R$ works for $q=41$ at $t=15$.
Use the interval transfer of \cite[\S 1]{M}, also in stronger form in
\cite[\S\S 4, 4.2]{B}. For any admissible $q$ at length $t$, color
$[(t-1)q]$ red on $A$ modulo $q$ and blue elsewhere. Each ordinary red sum
would be a modular one, so there is no red sum.
Every $t$-term progression on $[(t-1)q]$ has positive step at most $q-1$,
hence nonzero modulo $q$, and therefore hits red. Thus $(t-1)q<\SW(t)$.
Since $12\cdot 30=360>350$, $13\cdot 30=390>379$, and
$14\cdot 42=588>576$ (equivalently, at $t=15$ any admissible $q\ge 42$ would
already color $[576]$ because every $15$-term progression on $[576]$ has
positive step at most $\lfloor 575/14\rfloor=41<q$), none of the three
lengths permits a larger modulus.
\end{proof}

\section{The shortest period on the lower intervals for lengths 12, 13, and 14}\label{sec:period29}

A coloring (or word) on $[N]$ has \emph{period} $m$ if positions $i$ and
$i+m$ agree whenever both belong to $[N]$. For $t\in\{12,13,14\}$ take
$N=29(t-1)+1$. We use the two-start argument of \cite[Remark 4]{B}.
If $1\le m<29$ were a period of an admissible word, the progressions of
step $m$ starting at $1$ and at $2$ would both fit. Thus both $1$ and $2$
would be red, contradicting $1+1=2$. The lower construction works with
period $29$ for each $t$ here, since the longest nonzero-step cyclic blue
run has length $11$.

\begin{lemma}[Finite enumeration]\label{lem:period29}
For $t\in\{12,13,14\}$, the numbers of admissible words with period $29$
on $[29(t-1)+1]$ (lengths $320,349,378$) are $2,2,9$, respectively.
\end{lemma}
\begin{proof}
The red residues $A$ must contain $1$ by the progression of step $29$.
They are sum-free modulo $29$, since representatives of both summands in
$[29]$ and their ordinary sum all lie in the interval.
They must meet all $t$-term progressions of nonzero step modulo $29$.
Indeed, reverse the progression if needed so that its step is represented
by $d\in[14]$. Taking the initial term in $[29]$ gives an ordinary
progression ending at most at $29+14(t-1)\le N$. The converse follows
as in the lower example.

To reproduce the finite count, note that sum-freeness and $1\in A$
exclude $0,2,15$ (in particular $15+15\equiv 1$), as well as
any pair of consecutive residues. Take all choices of subsets without
consecutive elements on $\{3,\ldots,14\}$ and $\{16,\ldots,28\}$ and adjoin $1$.
The counts for strings of length $j$ satisfy
$f_0=1$, $f_1=2$, $f_j=f_{j-1}+f_{j-2}$, by conditioning on the last
bit. This gives $377\cdot 610=229{,}970$ candidates.
Discard a candidate whenever any two of its elements, allowing
repetition, sum to a member modulo $29$. For the remaining $6{,}216$,
compute $L_A=\max_{1\le d\le 14}L_A(d)$ by the successive-gap calculation
above with $A$ in place of $B$. The counts are
\[
\begin{array}{c|rrrrr}
 L_A & \le 10 & 11 & 12 & 13 & \ge 14\\\hline
 \text{count} &0&2&0&7&6{,}207
\end{array}
\]
We obtain the asserted numbers by keeping exactly $L_A<t$.

Write $10B=\{10b\bmod 29\mid b\in B\}$ for the dilation.
The two sets giving $L_A=11$ are
\[
 B=\{1,3,7,12,17,22,26,28\},\qquad
 10B=\{1,4,10,12,17,19,25,28\}.
\]
The seven further sets giving $L_A=13$ are obtained by deleting one
of $3,7,22,26$ from $B$, or one of $12,17,28$ from $10B$.
Each choice gives a different labeled word. We do not identify
words under any symmetry.

For each candidate a separate enumeration tested each interval
directly for a red sum and, if none occurred, for a blue progression.
The three lists agreed with the cyclic calculation.
The histogram also agreed when we read two consecutive copies of the
residue cycle in each nonzero step order and counted the longest blue run.
\end{proof}

This small computation concerns only period-$29$ words on
$29(t-1)+1$ positions. The upper-bound computations in
Section~\ref{sec:check} allow every coloring.

\section{Period-41 uniqueness and separation at length 15}\label{sec:rigidity}

At length $t=15$, we carry out the analogous shortest-period classification
on $[575]$ and then allow arbitrary changes to the periodic construction,
without imposing periodicity on the altered word.

\begin{theorem}\label{thm:gap}
At length $15$, there is exactly one admissible word of period $41$ on
$[575]$. Every other admissible word on $[575]$ differs from it in at least
$30$ positions.
\end{theorem}

Theorem~\ref{thm:gap} uses only the small finite checks detailed in this
section, independently of the reported refutation at $576$. It does not
assert that a second admissible coloring on $[575]$ exists, nor that
distance $30$ is attained.

\paragraph{Period 41.}
For a word of period $41$ on $[575]$, the step-$41$ progression
starting at $1$ forces residue $1$ red. The red residues are sum-free
modulo $41$ because positive representatives of the summands and
their sum fit by position $82$. Every cyclic progression of nonzero
step can be reversed if necessary to have step in $[20]$. Its initial
term may be represented in $[41]$, so a lift fits by $41+14\cdot 20=321$.
Consequently the red residues must pass the cyclic gap test in Section~2.

Here and below we give small exhaustive calculations in sufficient detail
to repeat without the search at length $576$. Start with $\{1\}$ and
adjoin progressively larger residues through $40$, retaining every
sum-free set at every size, including the initial one. Zero is impossible
since $0+0=0$. At each addition check every modular pair sum, including
doubles, against the enlarged set. No valid set is missed because every subset of a sum-free set is sum-free. For sizes $1$ through $14$ the counts are, in order,
\[
1,37,579,4613,19056,41343,51107,41277,24255,10641,3410,756,104,7.
\]
None extends beyond size $14$. Of the $197{,}186$ sets only $R$ passes
all twenty gap tests. The construction therefore gives the unique word
of period $41$. No smaller period $m$ works, since the progressions of
step $m$ starting at $1$ and $2$ would force both red, contradicting
$1+1=2$ as in Buehler \cite[Remark 4]{B}.

\paragraph{Finding a first new red.}
Let $I=[574]$ and $T=\{i\in I:i\bmod 41\in R\}$. Write $A$ for the
red positions in $I$ of any admissible word on $[575]$. If $A=T$,
position $575$ must be red, since the progression from $267$ to $575$
of step $22$ has its first fourteen positions outside $T$.
It suffices to handle $A\ne T$.

We claim that in this case $A\setminus T$ contains some $x\le 151$.
To check the claim, start with only $[151]\setminus T$ marked blue,
and no red marks. In one round mark red every position completing a
fifteen-term progression in $I$ whose other fourteen terms are already
blue. Do this simultaneously. Then mark blue the positive sums and
positive differences of marked reds, and the integer halves of even
marked reds, within $I$. Use doubles as well and keep all marks.
These implications follow from the two forbidden patterns. In particular
a red difference would add to the smaller red to give the larger.
The following cumulative counts reproduce the check, using all starts
$1\le a\le 574-14d$ for $1\le d\le 40$.
\[
\begin{array}{c|rrrrrrrrr}
\text{round}&0&1&2&3&4&5&6&7&8\\\hline
\text{red}&0&13&14&16&23&28&54&134&140\\
\text{blue}&114&147&154&170&212&261&423&434&434
\end{array}
\]
Every position is forced. The reference coloring satisfies these
initial blue marks, so the forced red set is $T$. This proves the claim.

\paragraph{Charging changes.}
Fix the least such $x$. We do not assume that any original red
before $x$ stays red. Make disjoint groups of members of $T$ for
which the group together with $x$ contains a Schur triple. Each group
costs at least one deletion from $T$. Use the following order.
\begin{enumerate}
\item Take $2x$ and then $x/2$ as singletons whenever they belong to $T$.
\item In decreasing order $y=574,\ldots,1$, take $(y,|y-x|)$
whenever both are unused members of $T$. The entries are distinct
because the case $y=x/2$ has already been handled. Mark the members
of each group used as soon as it is taken.
\end{enumerate}
Write $g$ for the number of groups. To count additions, for each $y\in T$
list all fifteen-term progressions $P\subset I$ with $P\cap T=\{y\}$.
There are $840$ entries in all. Order each list by increasing final term
and then increasing step.

For each group $G$, choose one listed progression $P_y$ for each member
and form $U=\bigcup_{y\in G}(P_y\setminus\{y\})$. Some position in
$U$ must be red. Otherwise every $y\in G$ is red, contrary to the
triple with $x$. Skip $U$ containing $x$ and replace every other $U$ by
\[
 V=\{v\in U:v>x,\ v\ne 2x\}.
\]
This loses no possible red by the minimality of $x$ and the sum
condition. An empty $V$ rules out this $x$. Each collection of $h$
pairwise disjoint nonempty sets $V$ requires at least $1+h$ new red
positions, including $x$. Even repeated use of the same group is
permitted here, since only disjointness of the insertion sets is required.

For reproducibility, enumerate all choices in group order, using
lexicographic order of the progression lists within a group, with the
first member's progression as outer index. Stably sort the resulting
sets $V$ by increasing cardinality. Starting with none, retain a set
if it is disjoint from every set already retained. Use the number
retained for $h$. Over the $114$ possible $x\in[151]\setminus T$
the empty-set cases are
$46,82,87,118,123,126,128$. For the other $107$ the count is
\[
\begin{array}{c|rrrrrr}
g+1+h&\le 29&30&31&32&33&\ge 34\\\hline
\text{number of }x&0&1&13&15&21&57
\end{array}
\]
The minimum of these bounds occurs at $x=52$ with $g=26$ and $1+h=4$.
Since the deletions and additions concern opposite original colors,
this proves the asserted distance on $I$ and hence on $[575]$.
It does not assert that distance $30$ is attained.
\hfill$\square$

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}